\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{154E60}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
pdftitle={Thurston's Problem 23 via two dilogarithms},
pdfauthor={Lee Grofman}]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/tree/main/preprints/#1-December-11-2026}{\emph{#2}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Thurston's Problem 23 via two dilogarithms\par}
\vspace{10pt}
{\large Lee Grofman\par}
\smallskip
14 December 2026
\end{center}
\begin{abstract}
Thurston's Problem 23 asks for two hyperbolic three-manifolds whose volumes have irrational ratio. Goel's rank criterion and his examples already give a stronger conclusion for the figure-eight knot and Whitehead link complements. We give a direct proof for this pair, conditional on OpenAI's period orbit bound and \'etale realization lemma. The two shapes are roots of unity in distinct imaginary quadratic fields. This reduces the proof to two split Kummer quotients and a two-by-two regulator determinant. The volume ratio is then transcendental.
\end{abstract}

\section{Why compare these two volumes?}
A finite cover multiplies hyperbolic volume by its degree. Thus two manifolds with a common finite cover have rationally related volumes. Thurston's Problem~23 \cite[p.~380]{T} asks us to show that some pair escapes this relation. Even proving that every volume is transcendental would leave the question open, since all could be rational multiples of a single transcendental number.

Let $M$ and $N$ be the complements in $S^3$ of the figure-eight knot and the Whitehead link, respectively, with their complete metrics of curvature $-1$.

\begin{theorem}[Conditional]\label{main}
Assume OpenAI's period orbit bound \cite[Theorem~7.3]{O} and \'etale realization lemma \cite[Lemma~3.1]{Z}. Then $\pi,\vol(M),\vol(N)$ are algebraically independent over $\Q$. In particular, $\vol(M)/\vol(N)$ is transcendental.
\end{theorem}

\paragraph{What is known conditionally.}
Goel's preprint \cite[Theorem~1.2(1)]{G} gives a rank criterion for algebraic independence of volumes in terms of the anti-invariant parts of Bloch classes. In Examples~4.3--4.5 he applies it to $M$, $N$ and the Weeks manifold. The claimed independence holds over a field containing $\qb(\pi)$, so it already implies Theorem~\ref{main} and answers Thurston's question under his hypotheses.

Krisman \cite[Theorem~C and Corollary~D]{K} studies each volume together with $\pi$. His Theorem~5.1 bounds the transcendence degree for several manifolds and their Chern--Simons invariants. Remark~6.1 uses two complex places for the related discriminants $-4$ and $-8$.

\paragraph{The simplification.}
The geometry of $M$ and $N$ singles out two shapes. Put $\rho=e^{\pi i/3}$ and $D(z)=\operatorname{Im}\Li_2(z)$ on the unit circle, where $\Li_2(z)=\sum_{n\ge1}z^n/n^2$. The ideal tetrahedron volume formula gives
\begin{equation}\label{shapes}
             \vol(M)=2D(\rho),\qquad \vol(N)=4D(i).
\end{equation}
Indeed, $M$ consists of two regular ideal tetrahedra. The regular ideal octahedron for $N$ has vertices $0,\infty,1,i,-1,-i$. Cutting along the diagonal from $0$ to $\infty$ gives four tetrahedra of shape $i$ \cite[Proposition~7.4 and Example~9.4]{P}.

Both shapes are roots of unity, and one field automorphism conjugates just one of them. We exploit these facts directly on the dilogarithm motive. Its square integral lets us bypass both the general mixed Tate period theorem used by Goel \cite{GP} and the path presentation at number-field points in Krisman's Hypothesis~C \cite{K}.

\newpage
\section{A sign change separates the two classes}
Work over $F=\Q(i,\rho)$, with its indicated embedding in $\C$, and put $t=2\pi i$. We use rational mixed Tate motives over $F$ \cite{DG}. We will change the embedding of $F$ in a regulator calculation. This avoids assuming any Galois action on the numerical volumes themselves.

\begin{lemma}\label{ext}
For $z=\rho,i$ there is an extension
\[
 0\longrightarrow\Q(0)\longrightarrow E_z\longrightarrow\Q(-2)
       \longrightarrow0,\qquad
 P(E_z)=\begin{pmatrix}1&\Li_2(z)\\0&t^2\end{pmatrix}.
\]
The classes $e_z=[E_z(2)]$ are linearly independent over $\Q$ in
$\Ext^1_{\MT(F)}(\Q(0),\Q(2))$.
\end{lemma}

\begin{proof}
By Dupont and Fres\'an \cite[Theorems~3.3 and 3.9]{DF}, the dilogarithm motive $L_z$ fits into
\[
  0\longrightarrow\Q(0)\longrightarrow L_z
    \longrightarrow K_z(-1)\longrightarrow0,
  \qquad
  P(L_z)=\begin{pmatrix}
  1&-\log(1-z)&\Li_2(z)\\
  0&t&t\log z\\
  0&0&t^2
  \end{pmatrix}.
\]
Here $K_z$ denotes the Kummer motive, and the matrix takes de Rham coordinates to Betti coordinates. We use principal values. The Kummer class vanishes in $F^\times\otimes_{\Z}\Q$ because $z$ is torsion. Thus $K_z(-1)$ splits, uniquely since there are no morphisms between the two distinct Tate weights. Pull back along its $\Q(-2)$ summand.

To read off the matrix, subtract $(\log z)/t$ times the last row from the middle row. This is a rational Betti basis change. In the quotient the last de Rham vector spans $F^2$ for the Hodge filtration, hence lies in the split $\Q(-2)$ summand. Keeping the first and last rows and columns gives $P(E_z)$.

At an embedding $\sigma:F\hookrightarrow\C$ the same computation gives the Hodge extension parameter $\Li_2(\sigma z)$ modulo $t^2\Q$. Indeed the top Hodge line in Betti coordinates is generated by $(\Li_2(\sigma z),t^2)$, and a rational change of lift changes the first entry by a rational multiple of $t^2$. Imaginary part therefore defines a rational linear functional on the extension classes, since $t^2$ is real.

The two quadratic fields $\Q(i)$ and $\Q(\sqrt{-3})$ are distinct. Consequently $F$ admits an automorphism fixing $i$ and taking $\rho$ to $\bar\rho$. At the given embedding and its composite with this automorphism, the matrix of the two functionals on $(e_\rho,e_i)$ is
\[
 \begin{pmatrix}D(\rho)&D(i)\\-D(\rho)&D(i)\end{pmatrix}.
\]
Its determinant is $2D(\rho)D(i)>0$ by \eqref{shapes}.
\end{proof}

\paragraph{The same argument for closed manifolds.}
For the primitive quadratic characters of discriminants $-3,-4$, the sine series give
\[
 2D(\rho)=3D(\rho^2)=\tfrac{3\sqrt3}{2}L(2,\chi_{-3}),
 \qquad D(i)=L(2,\chi_{-4}).
\]
The first equality follows by separating even and odd terms. For $d=-3,-4$, choose a quaternion algebra over $\Q(\sqrt d)$ ramified at two finite primes only. A torsion-free subgroup of finite index in the projective norm-one group of a maximal order gives a closed manifold. By Borel's formula \cite[Theorem~11.1.3]{MR}, its volume is a positive rational multiple of $|d|^{3/2}L(2,\chi_d)$. Thus the two closed volumes are rational multiples of the respective volumes in \eqref{shapes} and inherit the conclusion of Theorem~\ref{main}.

\newpage
\section{Verifying the hypotheses of the orbit bound}
We record the two checks needed to pass from Lemma~\ref{ext} to the period orbit. Both concern only the field $F$ and the two motives above.

\paragraph{A smooth pair.}
The systems allowed in \cite[\S8.1]{O} include smooth quasi-projective varieties relative to a smooth, possibly disconnected, divisor. Thus only one pair of opposite sides of the square needs to be suspended. By \cite[\S3]{DF} we have $L_z=H^2(X,B)$, with
\[
 X=\A_F^2\setminus\{zxy=1\},\qquad
 A=\{x(x-1)=0\},\quad C=\{y(y-1)=0\},\quad B=A\cup C
\]
inside $X$. Here $A$ and $C$ are smooth and meet transversely. The period over the square is $\int_0^1\int_0^1 z(1-zxy)^{-1}\,dx\,dy=\Li_2(z)$.

Following the suspension argument of \cite[Lemma~3.3]{Z}, take
$Y=\{uv=x(x-1)\}\subset X\times\A^2$. Write $Y_S$ for the inverse image of $S\subset X$. Both $Y$ and $Y_C$ are smooth by the Jacobian criterion. Let $r$ replace $(u,v)$ by $(1,x(x-1))$ and set $\epsilon=1-r^*$. We claim
\begin{equation}\label{susp}
          \epsilon H^3(Y,Y_C)\simeq H^2(X,B)(-1).
\end{equation}
Over $A$ the fiber is the contractible cross $uv=0$. The reset $r$ is homotopic to the identity on $(Y_A,Y_{A\cap C})$, by contraction to the origin followed by motion to $(1,0)$. The triple sequence and excision thus identify the left side with $\epsilon H^3(Y,Y_B)$.

Restriction to $u\ne0$ preserves cohomology of the latter pair. Indeed, the relative direct images to $X$ agree off $A$ and have zero stalks along $A$. On a small analytic polydisc there, use $f=x(x-1)$ and $y$ as coordinates. Contract $f$ to $a^2f$ by scaling $(u,v)$ to $(au,av)$ as $a$ decreases from $1$ to $0$. On the restricted space keep $u$ fixed and scale $v$ by $a^2$. Both homotopies preserve $Y_B$ and end over $A$. The restricted pair is $(X,B)\times\Gm$ and $\epsilon$ selects $H^1(\Gm)=\Q(-1)$, proving \eqref{susp}.

The isomorphisms use algebraic maps of pairs and external products. Betti comparison and \cite[Lemma~3.1]{Z} therefore give compatibility in de Rham and \'etale realizations as well. Taking the Tate twist back and then the pullbacks of Lemma~\ref{ext}, with saturated intersections of the Betti lattices as in \cite[\S8.1]{O}, presents $E_\rho\oplus E_i$.

\paragraph{Independence after realization.}
We use the number-field argument in the proof of \cite[Lemma~4.1]{Z} for $n=2$. Clear denominators to represent nonzero multiples of our classes by $c_1,c_2$ in $H=H^1_{\rm mot}(F,\Z(2))$. This group is finitely generated by the weight-two $K$-theory argument there. The coefficient sequence and Beilinson--Lichtenbaum comparison give
\[
 H/2^a H\ \hookrightarrow\ H^1_{\rm mot}(F,\Z/2^a(2))
       \ \simeq\ H^1(F,\Z/2^a(2)).
\]
By \cite[Lemma~3.1]{Z}, integral cocycles realizing the $c_j$ reduce to these images. In a $\Q_2$-linear dependence, scale the coefficients and the vector defining the coboundary to be integral. Reduction for every $a$ gives the same relation in $H\otimes\Z_2=\varprojlim H/2^a H$. Lemma~\ref{ext} then forces both coefficients to vanish over $\Q_2$.

\newpage
\section{The two translation directions}
\begin{proof}[Proof of Theorem~\ref{main}]
In the Betti bases above the dyadic Galois representation has two blocks
\[
 \begin{pmatrix}1&u(g)\\0&s(g)\end{pmatrix},\qquad
 \begin{pmatrix}1&v(g)\\0&s(g)\end{pmatrix},
 \qquad g\in\operatorname{Gal}(\bar F/F),
\]
where $s$ is the inverse square of the cyclotomic character. We show that $(u(g),v(g))$ for $g\in\ker s$ span $\Q_2^2$. Otherwise a nonzero linear combination $w=au+bv$ vanishes on $\ker s$. The block law
$w(gh)=w(h)+s(h)w(g)$ makes $w$ constant on fibers of $s$. Comparing $gh$ and $hg$ gives
\[
                  (s(h)-1)w(g)=(s(g)-1)w(h).
\]
Fixing $h$ with $s(h)\ne1$ shows that $w$ is a multiple of $s-1$. After twisting by $2$ this is a coboundary, contrary to the independence proved in Section~3.

Two independent translations generate a grid, Zariski dense in the plane by polynomial interpolation in each variable. Since the common character $s$ has infinite image in $\Gm$, the identity component of the Zariski closure has dimension three.

By \cite[Theorem~7.3]{O} the transcendence degree of the field of comparison entries is at least the dimension of this group. Thus
\[
  \operatorname{trdeg}_{\qb}\qb(t^2,\Li_2(\rho),\Li_2(i))\ge 3.
\]
The Fourier identity $\operatorname{Re}\Li_2(e^{2\pi ix})=\pi^2(x^2-x+1/6)$ for $0\le x\le1$ gives real parts $\pi^2/36$ and $-\pi^2/48$, respectively. By \eqref{shapes} the field displayed above is exactly $\qb(\pi^2,\vol(M),\vol(N))$. Its three generators are algebraically independent. Replacing $\pi^2$ by $\pi$ preserves transcendence degree. If $\alpha=\vol(M)/\vol(N)$ were algebraic, the relation $\vol(M)-\alpha\vol(N)=0$ would contradict this independence.
\end{proof}

\paragraph{Formal verification and disclosure.}
A separate Lean 4.24.0 development checks the Fourier evaluations, positivity, the sign argument, the translation and interpolation steps, and the conditional volume-ratio conclusion. It takes the regulator data, independence under realization, orbit transfer and the geometric volume identities as hypotheses. It does not verify the cited preprints or the full theorem. OpenAI ChatGPT generated the manuscript and the Lean development under the contributor's direction.

\begingroup\fontsize{9.4}{10.6}\selectfont
\renewcommand{\section}[2]{\par\medskip\noindent{\large\bfseries References}\par}

\endgroup
\end{document}